\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.07in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The cost of integer dilations in Nyman\textendash{}Beurling approximation},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\U}{\mathcal U}

\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\av}{\mathop{\mathrm M}\nolimits}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\spn}{\overline{\operatorname{span}}}
\allowdisplaybreaks[1]
\author{Rui Hao}
\dedicatory{\upshape This is the thirty-sixth paper in the series \emph{Complex Geometry of Integers}.}
\date{}
\title[The cost of integer dilations]{The cost of integer dilations in Nyman--Beurling approximation}
\begin{document}
\begin{abstract}
We compare the best squared errors obtained by dilating the fractional
part function by integers and by real numbers up to $N$.
The lower limit of their difference multiplied by $(\log N)^2$
exceeds $0.088$. For either error, the expansion
$a/\log N+b/(\log N)^2+o((\log N)^{-2})$ fails for every pair
of real constants, even outside an exceptional set of logarithmic
density zero. Both assertions are unconditional.
We separate the case of a zero off the critical line from the case
in which all zeros are on the line. In the latter case we obtain a
common almost periodic law for the decrease of both errors on
doubling $N$, in logarithmic mean absolute error. A smoothed M\"obius sum gives the required local
profiles without a hypothesis on zero spacing or simplicity.
\end{abstract}
\maketitle

\section{Two approximation errors}
In $\HH=L^2((0,\infty),dx/x^2)$ write $\chi=\ind_{[1,\infty)}$ and
$e_u(x)=\{x/u\}$. For an integer $N\ge2$ put $H=\log N$ and
\[
 d_N=\dist(\chi,\operatorname{span}\{e_n:1\le n\le N,\ n\in\mathbb Z\}),
 \qquad
 \delta_N=\dist(\chi,\spn\{e_u:1\le u\le N,\ u\in\R\}).
\]
We use the full half-line without an additional linear constraint.
On each interval $[n,n+1)$ a linear combination of integer dilates
is affine, with the same slope on every interval. A real dilation
can place a jump in the interior of such an interval.

\smallskip
\noindent\textbf{One extra dilation.}
Take $N=2$. On $[1,2)$ both $e_1$ and $e_2$ are affine, whereas
$e_{3/2}$ jumps at $x=3/2$. 
For a finite set $U$ of scales, let $E(U)$ be the least squared error
in $\HH$ over all linear combinations of the $e_u$ with $u\in U$.
Writing $G_{uv}=\langle e_u,e_v\rangle$ and
$b_u=\langle\chi,e_u\rangle$ for $u,v\in U$, we obtain
$E(U)=1-b^{\mathsf T}G^{-1}b$ for the two sets below. Reoptimizing
all coefficients gives
\[
 E(\{1,2\})\simeq 0.289964574,\qquad
 E(\{1,3/2,2\})\simeq 0.248415551.
\]
Thus adding $3/2$ reduces the squared error by approximately
$14.33\%$. Here $E(\{1,2\})=d_2^2$ and
$\delta_2^2\le E(\{1,3/2,2\})$, since the continuous problem allows every scale in $[1,2]$.
The two numerical calculations in \texttt{anc/} use the common
period $6$ of the sawtooth functions. One sums the weight over
periods before integration and the other integrates each piece
and bounds the tail. The proof below is independent of this example.

\begin{theorem}\label{gap}
One has
\[
 \liminf_{N\to\infty}(\log N)^2(d_N^2-\delta_N^2)>0.088 .
\]
The unscaled difference tends to zero if and only if the Riemann
hypothesis holds.
\end{theorem}

For $S\subset\mathbb N$ write
$\underline d_{\log}(S)=\liminf_{X\to\infty}X^{-1}
\sum_{2\le N\le e^X,\ N\in S}1/N$.

\begin{theorem}\label{second}
For either $D_N=d_N$ or $D_N=\delta_N$, and every $a,b\in\R$,
\[
 \underline d_{\log}\big\{N:
  |(\log N)^2 D_N^2-a\log N-b|>10^{-4}\big\}>0 .
\]
\end{theorem}

Write RH for the assertion that all nontrivial zeros of $\zeta$ lie
on the critical line. Under RH put
\[
 C_*=\sum_{\rho}\frac{m_\rho^2}{|\rho|^2},\qquad
 C_0=\sum_{\rho}\frac{m_\rho}{|\rho|^2}
      =2+\gamma_E-\log(4\pi).
\]
Here $\rho=1/2+i\gamma$ runs over distinct nontrivial zeros of both
signs, $m_\rho$ is their multiplicity and $\gamma_E$ is Euler's
constant. The usual unit-interval zero count gives convergence.
The identity for $C_0$ follows from the Hadamard product for the
completed zeta function at 0 and 1.

\begin{theorem}\label{rhcase}
Assume RH. The lower limit in Theorem~\ref{gap} is at least
$\kappa_0+\tfrac25(C_*-C_0)$, where $\kappa_0>0.088$ is given
in \eqref{kappa}. For both choices of $D_N$ one has
$HD_N^2\to C_*$. Put
\[
 F_N(D)=H^2(D_N^2-D_{2N}^2),\qquad \mu=C_*\log 2 .
\]
Both sets below have positive lower logarithmic density.
\[
 \{N:\min_{D=d,\delta} F_N(D)>\mu+1/4000\},
 \qquad
 \{N:\max_{D=d,\delta} F_N(D)<\mu-1/4000\}.
\]
\end{theorem}

The joint oscillation in Theorem~\ref{rhcase} is conditional.
Theorems~\ref{gap} and \ref{second} require no decision on RH.
Theorem~\ref{second} leaves open the sign of the remainder after
subtraction of the first term.

\subsection{Earlier work}
Nyman \cite{Nyman} and Beurling \cite{Beurling} related approximation
by fractional parts to the zeros of the zeta function.
B\'aez-Duarte \cite{BD} proved the discrete criterion.
Paper XVII of this series \cite{Hao17} estimates how fast the
integer projections approach their limiting projection. Here we
compare the best integer and real projections at the same cutoff.
Burnol \cite{Burnol} obtained the lower bound with squared
multiplicities. Bettin, Conrey and Farmer \cite{BCF} studied a
particular polynomial under additional hypotheses. The public
manuscript \cite[Theorem 1]{Adaptive} states the optimal first-order
limit under RH alone. We make no priority claim for that limit.
We give an independent proof because we need information about
the residuals at both ends of the interval of logarithmic dilations.
The argument in Section~\ref{off} is related to the strict
comparison for the anchored space in \cite[Proposition C$'$]{Span}
and to the continuous projection in \cite[Theorem E]{Span}.

The fixed-probe formula of \cite{Probe} and the step-space
projection in \cite[Theorem 4]{Step} involve the same function
$\log(2\pi)-\{x\}+\tfrac12\log(1-x^{-2})$ that occurs below.
Those works study perturbations of an anchored Selberg--M\"obius
approximant. Here both approximants are optimal in their respective
spaces. We also account for the common slope, the negative
logarithmic half-line and the extra cost of multiple zeros.
The online manuscripts are used for comparison only.

At the left endpoint we test the continuous residual against
functions orthogonal to every integer dilate. At the other end
we test the reflected residual against smoothed new translates.
Approximating the test itself on a shorter interval gives a
product of two errors, allowing us to compute pairings of order
$1/H$ from residuals of norm comparable to $H^{-1/2}$.

\section{The case of a zero off the line}\label{off}
Use the Mellin transform $\int_0^\infty f(x)x^{-s}\,dx/x$ with
$s=1/2+it$ and measure $dt/(2\pi)$. It takes
$\chi,e_u$ to $1/s,-u^{-s}\zeta(s)/s$ respectively.
Let $b(s)=(s-1)/s$. After multiplication by this unimodular
factor the closed span of all real dilates with $u\ge1$ is
$B H^2(\Re s>1/2)$, where $B$ is the Blaschke product of the
zeros in that open half-plane, normalized by conjugate pairing.

Indeed the generator $-b(s)\zeta(s)/s$ belongs to $H^2$.
In the isometric coordinates $f^\#(v)=e^{-v/2}f(e^v)$ the
multiplier $b$ subtracts convolution with $e^{-v/2}\ind_{v>0}$,
cancelling the negative tail of $e_1^\#$. The translation form
of Beurling's theorem gives the space generated by the inner
factor. Analytic continuation across each finite boundary point
excludes singular inner mass there, including at finite-order
zeros. Decay of order $1/s$ on the positive real axis excludes
a delay factor. We use the standard half-plane forms of
inner--outer factorization \cite{Duren}.

Let $P_c$ project onto the infinite continuous span. Applying
the reproducing kernel at 1 and its derivative to
$b/s=1/s-1/s^2$ gives
\begin{equation}\label{blaschke}
 A(s):=s\wh{P_c\chi}(s)
 =B(s)\left(B(1)+B'(1)\frac{s}{s-1}\right).
\end{equation}
In fact projection onto $BH^2$ sends $k_w(s)=(s+\bar w-1)^{-1}$
to $\overline{B(w)}B(s)k_w(s)$. Undoing $b$ gives the formula.
If there is a zero off the line, symmetry gives one to the right.
Then $B(1)>0$ and $B'(1)<0$. Each conjugate pair with real part
$\beta>1/2$ contributes
$((s-\beta)^2+\gamma^2)/((s-1+\beta)^2+\gamma^2)$.
Its logarithmic derivative at 1 is negative since
$u/(\gamma^2+u^2)$ increases on $[0,1]$ for $|\gamma|>1$.
The low range is covered by \cite[Theorem 5.1]{Platt} and the
usual zero count gives locally uniform convergence. Thus $A$
has a pole at 1.

Equality of the limiting distances would put $P_c\chi$ in the
closed integer span, by nesting. Each element of this span is
$ax$ on $(0,1)$ and $ax+c_n$ on $[n,n+1)$, with the same $a$,
by convergence on the first interval and then on each fixed cell.
The norm implies $c_n=O(n)$. In $\Re s>1/2$ its continued
transform is
\[
 \frac a{1-s}+\int_1^\infty(ax+c_{\lfloor x\rfloor})x^{-s}\,dx/x.
\]
Indeed multiplication by $b$ gives an $H^2$ function with the
required boundary values. For $\Re s>2$ the terms in $a$ cancel,
giving $A(s)=\sum_{n\ge1}(c_n-c_{n-1})n^{-s}$ with $c_0=0$.
Choose $\tau_j\to\infty$ with $n^{-i\tau_j}\to1$ for every $n$
by simultaneous approximation. Then $A(s+i\tau_j)\to A(s)$ in
that half-plane. A subsequence of $B(s+i\tau_j)$ converges locally
uniformly throughout $\Re s>1/2$ to a bounded analytic function.
By \eqref{blaschke} this would remove the pole at 1. This proves
strict inequality. Also $\delta_\infty>0$, since $b/s$ does not
vanish at a zero to the right. This proves Theorems~\ref{gap}
and~\ref{second} in this case.

\section{Profiles at the zeros}\label{profiles}
For the rest of the proof assume RH. Write
\[
 g(v)=e^{-v/2}\{e^v\},\quad c(v)=e^{-v/2}\ind_{v\ge0},\quad
 h_-(v)=e^{v/2}\ind_{v<0},\quad T_u f(v)=f(v-u).
\]
The Fourier transform uses $e^{-itv}$, and inner products are linear
in the first entry. Thus $E(t)=\wh g(t)=-\zeta(s)/s$.
The two spaces in these coordinates are generated by $T_u g$ for
$u=\log n$ or all $u\in[0,H]$. Denote either optimal residual by
$R_H$. The unitary multiplier $\U$ with symbol
\[
 U(t)=\frac{E(-t)}{E(t)}
 =\frac{s}{1-s}\pi^{1/2-s}
       \frac{\Gamma(s/2)}{\Gamma((1-s)/2)}
\]
takes $g$ to $g(-v)$, by the functional equation. The second
formula extends through zeros and all derivatives of fixed order
grow at most as powers of $\log(10+|t|)$.

For $m\ge1$ let $p_m$ represent evaluation at zero on polynomials
of degree $<m$ in $L^2(0,1)$, extended by zero. The Legendre
expansion $\sum_{j<m}(-1)^j(2j+1)P_j(2u-1)$ gives
$\|p_m\|^2=m^2$, $p_m(1)=(-1)^{m-1}m$ (endpoint trace).
For a finite set $S$ of zeros put
\[
 L_{H,S}(v)=\frac1H\sum_{\rho\in S}\rho^{-1}
                   e^{i\gamma v}p_{m_\rho}(v/H).
\]

\begin{proposition}\label{saturation}
For both spaces $H\|R_H\|^2\to C_*$ and
\[
 \lim_{H\to\infty}H\|R_H-L_{H,S}\|^2
     =C_*-\sum_{\rho\in S}m_\rho^2/|\rho|^2 .
\]
\end{proposition}

We prove an upper bound first. This also supplies short
approximants for use in Section~\ref{tests}.

\subsection{A uniform complex shift estimate}
Put $Q_w(t)=\zeta(s)/\zeta(s+w)$, $\wh V_w(t)=Q_w(t)/s$,
$x=\Re w>0$, $r=|w|$, $D_t=\log(10+|t|)$ and
$h_t=\min(1,(\log D_t)^{-1/2})$. Write
$L(a)=\exp(\exp(C\log^2(2+a)))$, increasing $C$ as needed.
For an absolute $r_0>0$ we have
\begin{align}
 \int_j^{j+1}\frac{|1-Q_w(t)|^2}{|s|^2}\,dt
 &\ll L(r/x)^2\frac{r^2}{x}
       \frac{D_j^2}{(10+|j|)^{7/4}}
       &&(r\le r_0),\label{small}\\
 \|V_w\|&\ll L(1/x)(10+|\Im w|)^{1/12}
       &&(0<x\le2).\label{large}
\end{align}

Here are details. For $\xi(s)=s(s-1)\pi^{-s/2}\Gamma(s/2)
\zeta(s)/2$ set $F(z)=\xi'(1/2+z)/\xi(1/2+z)$.
The paired product under RH gives $\Re F(z)>0$ in $\Re z>0$.
In particular $|\xi|$ increases horizontally there. We claim
\[
 |F(y+it)|\ll D_t(1+h_t/y)\qquad(0<y\le1).
\]
In the Taylor series about $1+it$ the constant term is $O(D_t)$.
For $j\ge1$ the coefficients are both $O(D_t)$ by the
positive-real-part coefficient bound on the unit disc and
$O(4^j)$ by Cauchy's estimate on the circle of radius $1/4$,
subtracting the constant term and using the Euler product and
Stirling's formula. For $y\ge h_t$ split the series at
$J=\lfloor\log D_t/(2\log 4)\rfloor$. The variation is
$O(4^J+D_t e^{-h_t J}/h_t)=o(D_t)$ at large heights.
For $y<h_t$ the half-plane Schwarz--Pick inequality bounds
$|F(y+it)|$ by $(h_t/y)|F(h_t+it)|$, as claimed.
For any fixed $x_0>0$ the same coefficient argument and Stirling's
formula give $\zeta'/\zeta(1/2+y+it)=o(D_t)$ uniformly for
$x_0\le y\le1$ as $|t|\to\infty$. Integration from $y=1$
therefore bounds the reciprocal by $O_{x_0,\eps}(e^{\eps D_t})$
for $x_0\le y\le2$.

Compare $\xi(s)$ first with $\xi(s+r)$ by monotonicity, then
move vertically by $\Im w$ and horizontally back to real part
$1/2+x$. Integrating the bound for $F$ and restoring elementary
factors gives
\[
 \log|Q_w(t)|\le C D_t\big(r+h_t\log(2r/x)\big)\quad(r\le r_0).
\]
Take $r_0$ sufficiently small. For
$\log D_t\ge C_1\log^2(2r/x)$ with $C_1$ sufficiently large,
this is at most $D_t/8$. Otherwise it is at most $\log L(r/x)$.
This bound applies also to $Q_{\lambda w}$ for $0<\lambda\le1$.
On a unit interval the local partial fraction formula for
$\zeta'/\zeta$ \cite[Ch.~IX]{Titch} yields
\[
 \int_j^{j+1}|(\zeta'/\zeta)(1/2+y+it)|^2dt\ll D_j^2/y
 \qquad(0<y\le r_0).
\]
Indeed each nearby pole contributes $O(y^{-1/2})$ in norm, there
are $O(D_j)$ with multiplicity and the remainder is $O(D_j)$.
The same estimate holds on bounded translates. Differentiate
$Q_{\lambda w}$ in $\lambda$ for almost every $t$. Minkowski's
inequality and $\int_0^1\lambda^{-1/2}d\lambda=2$ give \eqref{small}.

For $x<x_0$ integrate horizontally from a fixed small $x_0$ to $x$.
The additional logarithmic cost for the reciprocal at height $\tau$
is at most $C D_\tau(x_0+h_\tau\log(x_0/x))$. The same split, with
$x_0$ and $\eps$ sufficiently small, bounds the reciprocal by
$O(e^{D_\tau/12}L(1/x))$. Take $\tau=t+\Im w$ and use
$|\zeta(s)|\ll e^{D_t/3}$ by convexity. This proves \eqref{large}
since $1/3+1/12<1/2$. The bounds also give norm holomorphy
of $V_w$ on $\Re w>0$ by local domination.

\subsection{A smoothed sum}
Choose $0<\alpha<\beta<1$. Use the law $\nu$ of
$(\alpha+\beta)/2$ plus the sum of independent centred uniform
variables of widths $\ell_j=c_1/(j\log^2(ej))$ with
$\sum\ell_j=\beta-\alpha$. For $\lambda=\sigma+i\theta$ put
$k(\lambda)=\int e^{\lambda u}d\nu(u)$ and
$L_\theta=\log(e^4+|\theta|)$. For $\sigma\ge0$,
\[
 |k(\lambda)|\ll \exp(\beta\sigma-d|\theta|/L_\theta^2)
\]
for some $d>0$. After extracting $e^{\ell_j\sigma/2}$, each
factor contributes at most $\min(1,2/(\ell_j|\lambda|))$.
The first $\lfloor c_2|\theta|/L_\theta^2\rfloor$ contribute at
most $1/2$ each for sufficiently small $c_2$ and large $|\theta|$.
Fourier inversion gives a smooth density, also denoted by $\nu$.
Set $A(u)=\int_u^\infty\nu(v)\,dv$ and, for real $h\ge1$, put
\[
 M_h=c+\sum_{n\le e^h}\frac{\mu(n)}{\sqrt n}A(\log n/h)T_{\log n}g ,
\]
where $\mu(n)$ denotes the M\"obius function.

\begin{lemma}\label{smooth}
With $G_m(u)=\sum_{j=1}^m\binom mj
 u^{j-1}\nu^{(j-1)}(u)/(j-1)!$, one has
\[
 \wh M_h(\gamma+y/h)\longrightarrow\rho^{-1}\wh G_{m_\rho}(y)
 \text{ in }L^2_{\rm loc}(dy),\qquad
 h\|M_h\|^2\longrightarrow\sum_\rho\frac{\|G_{m_\rho}\|_2^2}{|\rho|^2}
 <\infty .
\]
Moreover $\int u^lG_m(u)du=\ind_{l=0}$ for $0\le l<m$.
\end{lemma}
\begin{proof}
On $\Re\lambda=2h$ the reciprocal Dirichlet series converges
absolutely. Invert the bilateral Laplace transform $k(\lambda)/\lambda$
of $A$ to obtain
\[
 M_h=\frac1{2\pi i}\int_{\Gamma_h}
       \frac{k(\lambda)}{\lambda}(c-V_{\lambda/h})\,d\lambda,
 \qquad \Gamma_h:\ \lambda=\min(2h,1/4+|\theta|/L_\theta^3)+i\theta .
\]
The deformation changes a bounded segment only and crosses no
pole. The integrand in norm, including the parametrization and a
factor $\sqrt h$, has an integrable majorant independent of $h$.
Indeed for $|\lambda|\le hr_0$ the ratio
$|\lambda|/\Re\lambda\ll L_\theta^3$, so \eqref{small} gives
$\sqrt h\|c-V_{\lambda/h}\|\ll
|\lambda|L(C L_\theta^3)/\sqrt{\Re\lambda}$.
Otherwise $h\ll1+|\theta|$ and $h/\Re\lambda\ll L_\theta^3$,
so \eqref{large} gives a polynomial in $1+|\theta|$ times
$L(C L_\theta^3)$. The log of the last factor is
$o(|\theta|/L_\theta^2)$, as is $\beta\Re\lambda$.

On bounded $\theta,y$ ranges, at $t=\gamma+y/h$ the multiplier
$1-Q_{\lambda/h}$ tends uniformly to
$1-(iy/(iy+\lambda))^{m_\rho}$. The preceding majorant controls
the error of truncating $\theta$ in the rescaled square norm.
For fixed truncation the tails in $t$ are uniformly small by
the summable bound \eqref{small}. In a fixed compact frequency
interval away from zero ordinates the difference is $O(1/h)$.
In a fixed small neighbourhood of a zero, for
$|t-\gamma|\ge Y/h$ and $Y>2\sup|\lambda|$ on the truncation,
factoring out the zero bounds it by
$O(h^{-1}+(h|t-\gamma|)^{-1})$. This costs
$O(h^{-1}+Y^{-1})$ in squared norm times $h$.
Thus first truncating $\theta$, then $t$, then $y$, exhausts
the energy at finitely many disjoint centres with arbitrarily
small limiting error. This proves the asserted norm limit once
the profiles have been identified.

For a fixed $m$ the inverse transform of the limiting multiplier is
\[
 \ind_{u>0}e^{-\lambda u}
 \sum_{j=1}^m(-1)^{j-1}\binom mj\lambda^j u^{j-1}/(j-1)! .
\]
Its norm grows at most polynomially on the limiting contour.
Integrating against $k(\lambda)/\lambda$ and moving back to
$\Re\lambda=1/4$ gives $G_m$, by inversion of the derivatives
of $\nu$. Horizontal end segments vanish by the bound for $k$.
Finally integration by parts multiplies the $l$th moment of $\nu$
by $\sum_{j=1}^m(-1)^{j-1}\binom mj\binom{l+j-1}{l}$,
which is $\ind_{l=0}$ for $l<m$ by finite differences.
\end{proof}

\subsection{Attainment and saturation}
For $|u|\le1/2$ we have $\|T_u g-g\|^2\ll |u|\log(e/|u|)$.
For $u>0$ compare $\{xe^{-u}\}$ and $\{x\}$ up to $x=1/u$ in
$dx/x^2$. The linear discrepancy costs $O(u)$ and crossings cost
$O(\sum_{j\le1/u}u/j)$. The tail and normalization contribute
$O(u)$. Translation invariance handles negative $u$.

Fix $\rho$ of multiplicity $m$ and $\phi\in C_c^\infty(0,1)$.
Write $E(\gamma+z)=c_\rho z^m+O(z^{m+1})$.
A permissible correction in the continuous space is
\[
 \frac{i^m H^m}{c_\rho}\int_0^1
  \phi(u)e^{i\gamma Hu}T_{Hu}g\,du.
\]
At $\gamma+y/H$ its transform tends in the full $L^2(dy)$ norm
to $\wh{\phi^{(m)}}(y)$. Indeed $E$ is bounded and
$H^m|E(\gamma+y/H)|\ll_\rho |y|^m$. Rounding $e^{Hu}$ down to an
integer changes the correction by $o(H^{-1/2})$ since the support
is bounded away from zero. Such derivatives are dense in the
orthogonal complement of the polynomials of degree $<m$ in
$L^2(0,1)$, by the distributional derivative criterion.
Corrections at distinct fixed centres are asymptotically orthogonal
at this scale by translation in $y$. The moments in
Lemma~\ref{smooth} give the projection $p_m$ of $G_m$.
Correcting $M_H$ at finitely many centres, then exhausting the
convergent sum there, proves $\limsup H d_N^2\le C_*$.

We give the dual argument for saturation. Any finite sum $W$ of
allowed translates satisfies
$\int W(v)e^{-i\gamma v}(v/H)^j\,dv=0$ for $0\le j<m$.
On $v<0$ it is a multiple of $h_-$, while $(\U W)(H+w)$ on
$w>0$ is a multiple of $c(w)$. We can consequently replace
$e^{i\gamma v}(v/H)^j$ by its restriction to $(0,H)$ plus
bounded $L^2$ corrections at the ends, preserving orthogonality
exactly. The left correction is its projection against $h_-$,
defined by the convergent integral.

For the right tail expand in $w=v-H$. For each power
$e^{i\gamma w}w^l\ind_{w>0}$ insert a damping factor
$e^{-\eta w}$ and apply $\U$. At frequency $\gamma+\xi$ the
transform becomes $U(\gamma+\xi)l!/(\eta+i\xi)^{l+1}$.
Subtract the degree $l$ Taylor polynomial of $U(\gamma+\xi)$
in the numerator. The resulting remainder converges in $L^2$,
by domination by a constant near zero and $O(1/|\xi|)$ at infinity.
The polynomial part in time consists of derivatives of order at
most $l$ of the damped power, remodulated at $\gamma$.
There are no boundary masses. Against $(\U W)(H+\cdot)$ this
part may be projected onto $c$, and its scalar coefficient
converges by exponential decay. Undo $\U$ to obtain a fixed
$L^2$ representative of the tail pairing. The original integral
converges as $\eta\downarrow0$ since each $W$ decays at both ends.

Thus the right correction is a finite sum of translates by $H$
of fixed $L^2$ functions with bounded coefficients. Its pairing
with $c$ tends to zero. The left correction is orthogonal to $c$.
The corrected tests annihilate the closed span, and removing
their corrections against $R_H$ costs $O(\|R_H\|)=o(1)$. Hence
\[
 \int_0^H R_H(v)e^{-i\gamma v}(v/H)^j\,dv
   =\ind_{j=0}/\rho+o(1)\quad(0\le j<m).
\]
Both $H\langle R_H,L_{H,S}\rangle$ and $H\|L_{H,S}\|^2$
therefore tend to $\sum_{\rho\in S}m_\rho^2/|\rho|^2$, the
second by oscillation at distinct frequencies. Nonnegativity of
the squared difference and exhaustion of $S$ give the matching
lower bound and Proposition~\ref{saturation}.

\section{Tests at the two endpoints}\label{tests}
Write $\mathcal W_H f(w)=(\U f)(H-w)$. Reflection after the
multiplier sends $T_u g$ to $T_{H-u}g$. Let $Z_H=\mathcal W_H R_H$
and $b_\rho=p_{m_\rho}(1)$. A test $f$ will equal a constant
multiple of $h_-$ on the negative half-line. On the positive
half-line it is locally of bounded variation, with both its
supremum and its variation on $[j,j+1]$ of order $O_f(e^{-j/2})$.

\begin{lemma}\label{test}
For the continuous residual on the left and either reflected residual
on the right,
\begin{align}
 H\langle R_H,f\rangle
 &=\sum_\rho \frac{m_\rho^2}{\rho}
                  \overline{\wh f(\gamma)}+o(1),\label{left}\\
 H\langle Z_H,f\rangle
 &=\sum_\rho e^{-i\gamma H}\frac{b_\rho U(-\gamma)}{\bar\rho}
                  \overline{\wh f(\gamma)}+o(1).\label{right}
\end{align}
In the reflected problem the distance of $f$ to the old reflected
space is $O_f(H^{-1/2})$.
\end{lemma}
\begin{proof}
Subtract a multiple of $\phi*g$ where $\phi\in C_c^\infty(0,1)$
has $\int\phi(u)e^{-u/2}du=1$, making the test causal.
This changes no values at the zeros. The derivative falls on $\phi$,
so the decay conditions persist. For the reflected integer space
one rounds $N e^{-u}$ to a neighbouring positive integer in $[1,N]$,
at exponentially small norm cost by the translation bound.
For the remaining test, $\sigma=(\partial_v+1/2)f$ is a finite
measure with exponentially small tail, including any jump at 0 as
an atom, and $f=\sigma*c$.

Take $h=H/4$. Modulo the appropriate old space one may replace
$\sigma*c$ by $\sigma*M_h$ with exponentially small error.
Indeed truncate $\sigma$ at $H/4$, incurring $O_f(e^{-H/8})$
in both convolutions. All shifts of $g$ then lie in $[0,H/2]$.
Rounding the reflected grid costs $O(\sqrt H e^{-H/4})$ per unit
coefficient, while the sum of absolute coefficients is
$O_f(e^{H/8})$. This proves the distance bound.

To evaluate the pairing, approximate $R_H$ by $L_{H,S}$ with
$S$ closed under conjugation. By Proposition~\ref{saturation}
and the norm bound on $\sigma*M_h$, the error after scaling by
$H$ has arbitrarily small upper limit as $S$ increases.
At frequency $\gamma+y/H$, the profile of $\sigma*M_h$
is $\wh f(\gamma)\wh G_m(y/4)$ by Lemma~\ref{smooth}, since
$\wh\sigma(\gamma)=\rho\wh f(\gamma)$. Local convergence suffices
in pairing with a fixed profile, by the uniform rescaled norm bound
and truncation in $y$. For the left residual the time profile is
$p_m(u)/\rho$. For the reflected residual it is
$e^{-i\gamma H}U(-\gamma)p_m(1-u)/\bar\rho$,
since reflection takes frequency $t$ to $-t$ with multiplier
$e^{-itH}U(-t)$. Replacing $U(-\gamma-y/H)$ by $U(-\gamma)$
costs $o(1)$ against each rescaled profile by dominated convergence.
Pairing with $4G_m(4u)$ evaluates the polynomial at zero in
either case, giving $p_m(0)=m^2$ or $p_m(1)=b_\rho$.
The resulting series converge absolutely since
$\wh f(t)=O_f((1+|t|)^{-1})$.
\end{proof}

\section{The part lost on the integer grid}
On $v>0$ let $Q$ project cell by cell onto multiples of $e^{-v/2}$,
the cells being $[\log n,\log(n+1))$. Extend $Q$ by zero on
$v<0$ and write $\widetilde f=\ind_{v>0}f-Qf$.
Let $P$ project onto the line through $h_-+\widetilde g$.
Put
\[
 z_0(v)=\sum_\rho \frac{m_\rho}{\rho}e^{i\gamma v},\quad
 \alpha_0=\sum_\rho m_\rho/\rho^2,
\]
\[
 r(v)=\tfrac12\ind_{v>0} e^{-v/2}\log(1-e^{-2v}),\quad
 W_0=(1-P)(\alpha_0h_-+\widetilde g-\widetilde r).
\]
Here and below the zero series with coefficients bounded by
$O(m_\rho^2/|\rho|)$ converge in $L^2$ on unit intervals uniformly
in the location of the interval. Indeed the sums of their absolute
coefficients on unit frequency intervals are
$O(\log^2(10+|j|)/(1+|j|))$. Majorizing a unit interval by a
translate of a fixed smooth compactly supported function and
expanding the square bounds the integral by a constant times the
sum of squares of these block sums, by rapid Fourier decay.
The same bound applies to tails.

The explicit formula for the Chebyshev function \cite[Ch.~XVII]{Davenport}
gives, almost everywhere for $v>0$,
\[
 z_0(v)=e^{v/2}-e^{-v/2}(\psi(e^v)+\log(2\pi))-r(v).
\]
The usual symmetric sum agrees with the local square limit.
Consequently $\widetilde z_0=\widetilde g-\widetilde r$ cell by cell.
Write $G=\|\widetilde g\|^2$, $D=\langle\widetilde g,\widetilde r\rangle$,
$R=\|\widetilde r\|^2$, $a=1-\alpha_0$ and $A=(a+D)/(1+G)$.
Direct projection gives
\begin{equation}\label{kappa}
 W_0=A(h_-+\widetilde g)-a h_--\widetilde r,\qquad
 \kappa_0=\|W_0\|^2=R+\frac{a^2G-2aD-D^2}{1+G}.
\end{equation}
The appendix proves $\kappa_0>0.088$ by rational bounds.

Every $e_n^\#$ is a multiple of $g$ plus a cell function on
$v>0$, by subtracting $g/n$. Thus $W_0$ is orthogonal to the
integer space and to $c$. To apply \eqref{left} truncate the
logarithm in $r$ from below at $-M$ before projection, giving
$W_M\to W_0$ in norm. The corresponding coefficients $A_M$
are bounded. Apply Lemma~\ref{test} to $W_M-A_M g$, which is a test.
Subtracting this multiple of $g$ changes neither the pairing with
the residual nor any value at a zero. Uniformly in $M$, at $t=\gamma$,
\[
 |\wh W_M(t)|\ll\log(2+|t|)/(1+|t|).
\]
For the logarithm integrate directly up to $1/|t|$ and by parts
afterwards, using monotonicity and the bound by the untruncated
singularity. The weighted cell means of the truncated logarithm
are monotone with bounded first value, and those of $\{x\}$
are bounded. Their step functions times $e^{-v/2}$ have finite
variation, since the means of $\{x\}$ increase to $1/2$ as
shown below. The transform of $g$ itself need only be bounded
at the zeros, where it vanishes.

Let $R_H$ now be the continuous residual. The squared norm of its
difference from the integer residual equals $d_N^2-\delta_N^2$ by
nesting. The latter residual is orthogonal to $W_M$.
By Cauchy--Schwarz and \eqref{left}, taking $H\to\infty$ first
and then $M\to\infty$, we obtain
\[
 \liminf H\sqrt{d_N^2-\delta_N^2}
 \ \ge\ \kappa_0^{-1/2}
    \Re\sum_\rho\frac{m_\rho^2}{\rho}\overline{\wh W_0(\gamma)} .
\]
With $m_\rho^2$ replaced by $m_\rho$, the sum equals $\kappa_0$.
Indeed the negative half-line supplies the pairing with
$\alpha_0 h_-$, and on the positive half-line one pairs $z_0$
with $W_0$. This is justified by the uniform local square bound
and the exponential tail of $W_0$.

We check the sign of every extra term. Let $A_n,B_n$ be the
$dx/x^2$ means on $[n,n+1)$ of $\tfrac12\log(1-x^{-2})$ and
$\{x\}$ respectively. Set $A_0=B_0=0$ and
$\mathcal A(s)=\sum_{n\ge1}(A_n-A_{n-1})n^{-s}$, with $\mathcal B$
defined similarly. The $A_n$ increase from $A_1=3\log 2-
\tfrac32\log3-1>-.57$ to zero. The $B_n$ increase to $1/2$
because the densities $n(n+1)/(n+u)^2$, $0<u<1$, have increasing
successive likelihood ratios and tend uniformly to one.
Cell integration and the logarithmic derivative of the beta integral
yield
\[
 \rho\wh W_0(\gamma)=
 -a\frac{\rho}{\bar\rho}
 +\tfrac12\big(\gamma_E+\psi_\Gamma(1+\rho/2)\big)
 +\mathcal A(\rho)-A\mathcal B(\rho),
 \qquad \psi_\Gamma=\Gamma'/\Gamma .
\]
Indeed $\rho\wh r(\gamma)=-(\gamma_E+\psi_\Gamma(1+\rho/2))/2$
and $\wh g(\gamma)=0$.

Since $2/|\rho|^2\le C_0<.047$, we have $\gamma^2/4>10$,
$\alpha_0<0$, and $a\le1+C_0$. The first real part is
$a(1-1/(2|\rho|^2))>.9875$. For the second, the first ten
terms of the digamma series give the lower bound
\[
 \tfrac12\sum_{j=1}^{10}
 \left(\frac1j-\frac{j+1/4}{(j+1/4)^2+10}\right)>.84
\]
and all remaining real parts are positive.
Approximation by the constant $1/2$ on each cell gives $G\le1/4$.
Subtracting the global mean in $y=1/x$ gives
$R\le 1-\pi^2/12<.178$ by twice differentiating the log of
$\int_0^1(1-y^2)^zdy$ at zero and dividing by four.
Thus $|A|\le 1+.047+\sqrt{.178}/2<1.26$. It follows that
\[
 \Re(\rho\wh W_0(\gamma))>
 .9875+.84-.57(1+1/\sqrt2)-1.26/2>1/5 .
\]
Each extra term has real part at least
$(m_\rho^2-m_\rho)/(5|\rho|^2)$. Squaring the lower bound proves
the gap assertion of Theorem~\ref{rhcase}. Together with
Proposition~\ref{saturation} this completes Theorem~\ref{gap}.

\section{The gain from doubling}
In this section $\ell=\log 2$. Put
\[
 A_1(v)=\sum_\rho\frac{b_\rho U(\gamma)}{\rho}e^{i\gamma v},
 \qquad A_2(v)=\sum_\rho\frac{b_\rho U(\gamma)}{\bar\rho}e^{i\gamma v},
 \qquad J(v)=\int_0^\ell |A_2(v+x)|^2\,dx .
\]
Both series converge in the uniform local square sense used above.
Thus $J$ is a uniform limit of trigonometric polynomials. Write
$\av$ for the mean over $[0,X]$ as $X\to\infty$.
Then $\av J=\ell C_*=\mu$.

\begin{proposition}\label{joint}
For each of the two distances one has
\[
 \liminf_N(F_N(D)-J(\log N))\ge0,\qquad
 \lim_{X\to\infty}\frac1X\sum_{2\le N\le e^X}
 \frac{|F_N(D)-J(\log N)|}{N}=0 .
\]
\end{proposition}

\begin{proof}
Let $P_-$ project onto the negative half-line orthogonal to $h_-$.
Since $\mathcal W_H$ reflects the old space to nonnegative shifts
of $g$, $P_-Z_H=P_-\mathcal W_H c$. In fact
\[
 (\mathcal W_H c)(w)=e^{(w-H)/2}K(e^{w-H}),\qquad
 K(y)=\sin(2\pi y)/(\pi y).
\]
This follows by Mellin transformation from
$\int_0^\infty K(y)y^{s-1}dy=
2(2\pi)^{-s}\Gamma(s)\cos(\pi s/2)/(1-s)$.
As $K$ is bounded, $H\|P_-Z_H\|\to0$.

Take $Y=\int_0^\ell\phi(r)T_{-r}g\,dr$ with
$\phi\in C_c^\infty(0,\ell)$ and write $B_Y=P_-Y$.
The smoothed function $Y-B_Y$ is a test in Lemma~\ref{test},
since on the positive axis its derivative falls on $\phi$.
Also $\wh Y(\gamma)=0$. From \eqref{right}, replacing $\gamma$
by $-\gamma$ and using $U(-t)=\overline{U(t)}$, we get
\begin{equation}\label{functional}
 H\langle Z_H,Y\rangle
   =-\int_0^\infty A_1(H+x)\overline{B_Y(-x)}\,dx+o(1).
\end{equation}
Here $B_Y$ has an exponential tail, so the pairing is legitimate.
The reflected enlarged space contains $Y$ in the continuous case.
In the integer case round $Ne^r$ down in the integral. The error
is $O_\phi(\sqrt{H/N})$ and does not affect \eqref{functional}.
After subtracting the projection onto the old reflected space,
the resulting new direction converges in norm to $B_Y$, by
Lemma~\ref{test} and orthogonality.

On $x>0$ put $h(x)=e^{-x/2}$ and let $P_h$ be projection onto it.
The functions $B_Y(-x)$ span a dense subspace of
\[
 \mathcal K=(1-P_h)L^2(0,\ell)
 =\big(L^2(0,\ell)\oplus\C\,\ind_{x>\ell}e^{-(x-\ell)/2}\big)
      \ominus\C h .
\]
Indeed a single $T_{-r}g$ evaluated at $-x$ for $0<r<\ell$ is
$e^{(r-x)/2}-e^{(x-r)/2}\ind_{0<x<r}$. The first term is removed
by projection and the second supplies a dense family of steps
after weighting. Smooth averages recover these vectors by
translation continuity. The range is closed since
$\|(1-P_h)f\|^2\ge e^{-\ell}\|f\|^2$ on $L^2(0,\ell)$.

Put $B(v)=\int_0^\infty A_1(v+x)e^{-x/2}dx$.
The coefficients are $b_\rho U(\gamma)/|\rho|^2$, so
$B-A_1=A_2$ and $B'=B/2-A_1$ locally in the weak sense.
The squared norm of the functional on $\mathcal K$ in
\eqref{functional} is therefore
\[
 \int_0^\ell |A_1(H+x)|^2dx+|B(H+\ell)|^2-|B(H)|^2=J(H).
\]
The first expression follows by the orthogonal decomposition of
$\mathcal K$, and the second by differentiating $|B|^2$.
The representing vectors form a relatively compact set because
the translates on $[0,\ell]$ are uniformly approximable in $L^2$
by translates of finite sums and $B$ is bounded. For any fixed
tolerance choose finitely many independent $B_Y$ approximating
this whole set by their span. The Gram matrix of the corresponding
new directions tends to the invertible Gram matrix of the $B_Y$.
By nesting, $F_N(D)$ is the squared norm of the projection of
$HZ_H$ onto all the new directions. Using just this finite
matrix gives the asserted lower bound as the tolerance tends to
zero.

For the mean take $f(v)=D_{\lfloor e^v\rfloor}^2$. It decreases
and is $(C_*+o(1))/v$. Substitution gives
\[
 \int_1^X v^2(f(v)-f(v+\ell))\,dv
 =\int_{1+\ell}^X(2\ell v-\ell^2)f(v)dv
   -\int_X^{X+\ell}(v-\ell)^2 f(v)dv+O(1)
 =\mu X+o(X).
\]
Replacing this by the sum of $F_N(D)/N$ costs $O(1)$.
The cell length and weight errors sum absolutely, and the shifted
cells are disjoint, so their variations weighted by
$O((\log N)^2/N)$ have bounded sum. Uniform continuity gives
the same logarithmic mean for $J(\log N)$. The negative part
of the difference tends to zero, proving the assertion.
\end{proof}

\section{A surviving frequency}
Write $a_\gamma=b_\rho U(\gamma)/\bar\rho$, so
$a_{-\gamma}=\overline{a_\gamma}$. For any $\omega>0$,
\[
 \av_v J(v)e^{-i\omega v}
 =\frac{e^{i\omega\ell}-1}{i\omega}
       \sum_{\gamma-\lambda=\omega}a_\gamma\overline{a_\lambda}.
\]
This follows by local square convergence. The sum is absolutely
convergent by Cauchy--Schwarz, since either endpoint determines
the other.

We first bound $C_*$. Platt \cite[Theorem 5.1]{Platt} proves
simplicity up to height $K=10^{10}$ and beyond. For integers
$k\ge K$ the number of ordinates in $[k,k+1)$ with multiplicity is
at most $2\log k$. Indeed at $s=2+i(k+1/2)$ each contributes
at least $3/5$ to $\Re(\xi'/\xi)(s)$, and all contributions are
positive. The logarithmic derivative formula bounds this real
part by $4+\tfrac12\log(k+1)$. To see the latter bound, use
$|\zeta'/\zeta(s)|\le\sum_{n\ge2}(\log n)n^{-2}<2$,
the two rational terms, and
$\Re\psi_\Gamma(1+iu)=-\gamma_E+
\sum_{j\ge1}u^2/(j(j^2+u^2))\le 2+\log(1+|u|)$
by splitting at $\lceil |u|\rceil$. Hence
\[
 C_*-C_0\le 8\sum_{k\ge K}(\log k)^2/k^2 <10^{-6},
 \qquad C_*<0.046193 .
\]

Let $u,v$ be the first two positive ordinates and $\omega=v-u$.
Use the first 128 positive ordinates together with their negatives
as a set $S$. The accompanying program \texttt{frequencies.py}
uses Arb ball arithmetic \cite{Arb} at 160 bits. It encloses the
128 ordinates by \texttt{acb.zeta\_zeros}, checks their separation,
and verifies
\[
 \sum_{\gamma\in S}|a_\gamma|^2>0.040800,\quad
 2|a_v a_u|>0.006720,\quad 6.88<\omega<6.89 .
\]

For each $\gamma\in S$ it evaluates
$\zeta(1/2+i(\gamma\pm\omega))$. The four incidences from the pairs
$(v,u),(-u,-v)$ are skipped. All other 508 absolute values
exceed $10^{-12}$, so even a collision with an unlisted ordinate
is excluded at these endpoints. The two designated contributions
are equal. The remaining pairs have both endpoints outside $S$,
and together have modulus at most $C_*-\sum_S|a_\gamma|^2$.
The sum over pairs thus has modulus greater than $0.001327$.
Multiplication by $2\sin(\omega\ell/2)/\omega$ gives
\[
 |\av_v J(v)e^{-i\omega v}|>0.000258 .
\]
All finite comparisons, including the last sine bound, are given
in the program. The imported finite simplicity theorem is used
here to bound the uncomputed tail and to assign multiplicities.

Choose $b(v)=\cos(\omega v+\theta)$ such that $\av(Jb)>0.000258$.
With $\epsilon=1/4000$ the two bounded functions
$(1+b)(J-\mu-\epsilon)$ and $(1-b)(\mu-\epsilon-J)$
have positive means. They also have these means on the logarithmic
grid with weights $1/N$ by uniform continuity. Outside the
respective sets of Theorem~\ref{rhcase}, their positive parts
are bounded by $2\sum_{D=d,\delta}|F_N(D)-J(\log N)|$ there.
Proposition~\ref{joint} gives mean zero for the latter expression.
Boundedness now gives positive lower logarithmic density for
each set. This proves Theorem~\ref{rhcase}.

Finally fix either distance. In Theorem~\ref{second}, if $a\ne C_*$
the deviation tends to infinity in absolute value. Otherwise put
$E_N=H^2D_N^2-aH-b$. Then
\[
 F_N(D)-\mu=E_N-\left(\frac H{H+\ell}\right)^2 E_{2N}+o(1).
\]
On the upper set of Theorem~\ref{rhcase}, for all sufficiently
large $N$ at least one of $|E_N|,|E_{2N}|$ exceeds $10^{-4}$.
If $S$ is the set where this happens for $|E_N|$, its logarithmic
weight up to $2X$ is at least one third of the upper set's weight
up to $X$, apart from a bounded error, since the weight at $2N$
is $1/(2N)$. This completes the proof of Theorem~\ref{second}.

\appendix
\section{A rational lower bound for the cell constant}
\label{sec:cell-certificate}

The following calculation proves $\kappa_0>0.088$ in the critical-line
case. The finite arithmetic in \texttt{check.py} uses rational numbers
only. The proof needs no numerical information about individual zeros.

\paragraph{The zero sum.}
With $\rho=1/2+i\gamma$ and multiplicities counted once as weights,
conjugation gives
\[
 \alpha_0=-C_0+\frac12\sum_{\rho}\frac{m_\rho}{|\rho|^4}.
\]
The two conjugate terms give $2/|\rho|^2\le C_0$, so
$a=1-\alpha_0\ge 1+C_0-C_0^2/4$.
We use the bounds
\[
 0.04619<C_0=2+\gamma_E-\log(4\pi)<0.046192,\qquad a>1.0456 .
\]
For completeness, set $K=44$ and put
$L(x)=2\sum_{j=0}^{K-1}x^{2j+1}/(2j+1)$. For $0\le x\le1/3$,
\[
 0\le 2\operatorname{arctanh}(x)-L(x)
 \le \frac{2x^{2K+1}}{(2K+1)(1-x^2)}<10^{-42}.
\]
This encloses $\log 2$ and $\log(1+1/n)$ at $x=1/3$ and
$x=1/(2n+1)$, respectively. Use the alternating sums of 12 and 13
terms for both arctangents in
$\pi=16\arctan(1/5)-4\arctan(1/239)$.
Then $\log(4\pi)=3\log 2+2\operatorname{arctanh}((\pi-2)/(\pi+2))$.
For $M=64$ and $H_M=\sum_{j=1}^M1/j$ the Euler--Maclaurin bounds are
\[
 B_M-\frac{1}{120M^4}<\gamma_E<B_M,\qquad
 B_M=H_M-6\log 2-\frac{1}{2M}+\frac{1}{12M^2}.
\]
Indeed, in the integral for $H_M-\log M-\gamma_E$, the factor
$1/t-1/(e^t-1)$ multiplying $e^{-Mt}$ lies between
$1/2-t/12$ and $1/2-t/12+t^3/720$ for $t>0$.
This follows by bounding each summand in
$\tfrac12\coth(t/2)=1/t+2t\sum_{j\ge1}(t^2+4\pi^2j^2)^{-1}$
by the first two alternating truncations in $t^2$.

\paragraph{Cell integrals.}
In the variable $y=e^{-v}$ the weight $e^{-v}\,dv$ becomes Lebesgue
measure with reversed orientation. On $I_n=[1/(n+1),1/n]$ write
\[
 p(y)=1/y-n,\qquad q(y)=\tfrac12\log(1-y^2),\qquad
 [f,h]_n=\int_{I_n}fh-n(n+1)\int_{I_n}f\int_{I_n}h .
\]
Thus $G,D,R$ are the sums of $[p,p]_n,[p,q]_n,[q,q]_n$ respectively.
The constant $\log(2\pi)$ in the second function disappears on
centering. Both $p$ and $q$ decrease on each cell, so $[p,q]_n\ge0$.

Direct integration gives
\[
 [p,p]_n=1-n(n+1)\log^2(1+1/n)
 \ge \frac{1}{12(n+1/2)^2}.
\]
To check the inequality, put $x=1/(2n+1)$ and expand
$1-(1-x^2)(\operatorname{arctanh}(x)/x)^2$. The coefficient of
$x^{2k}$ in the squared quotient is
$(k+1)^{-1}\sum_{j=0}^k(2j+1)^{-1}$.
These averages decrease, so all terms after the leading $x^2/3$
in the difference are nonnegative.
Integrating $1/(12(t+1/2)^2)$ from $21$ to infinity gives the
lower bound $1/258$ for the terms with $n\ge21$.

For $n\ge9$, the oscillation of $p$ on $I_n$ is one, and that of $q$
is at most $1/(n(n^2-1))$ by the derivative bound.
The variance of a bounded variable is at most one quarter of its
squared range. Cauchy--Schwarz therefore gives
\[
 0\le\sum_{n\ge9}[p,q]_n
 \le \frac{81}{320}\sum_{n\ge9}n^{-5}
 \le \frac{81}{320}\frac{1}{4\cdot8^4}<0.000016 .
\]
All omitted terms of $R$ are nonnegative.

\paragraph{Finite arithmetic and errors.}
The exact comparisons after allowing for the errors below are
\[
 \sum_{n=1}^{20}[p,p]_n+\frac1{258}>0.080235,\qquad
 \sum_{n=1}^{8}[p,q]_n<0.0511268,\qquad
 \sum_{n=1}^{2}[q,q]_n>0.108305 .
\]
On the first cell put $u=1-y$ and use
\[
 p=\sum_{j\ge1}u^j,\qquad
 q=\tfrac12\left(\log u+\log 2-\sum_{j\ge1}\frac{(u/2)^j}{j}\right).
\]
For the other cells use $q=-\tfrac12\sum_{j\ge1}y^{2j}/j$.
Keeping the first $K$ terms of each series gives uniform errors
at most $\delta=2^{-K}$ by geometric summation, since $u\le1/2$
on the first cell and $y\le1/2$ elsewhere.
The logarithmic singularity is integrated exactly. For $b=1/(k+1)$
and $T=\log 2+b$, the moments of $u^k(\log u)^j$ on $[0,1/2]$
for $j=0,1,2$ are $2^{-k-1}b$ times $1,-T,T^2+b^2$, respectively.
Replacing $\log 2$ by $L(1/3)$ in these three formulas shifts
$\log u$ by a constant, with no effect on the centered products.
On the remaining cells, integration of powers is rational except for
$\int_{I_n}y^{-1}\,dy$. Its error in a centered product with the
truncated $q$ is less than $10^{-42}$ since $|q|\le1$ there.

To bound the truncation error, use
$|[f,h]_n|\le2\|f\|_{\infty,I_n}\int_{I_n}|h|$,
$\int_0^1|p|\le1$ and
$\int_0^1|q|\le\tfrac12\int_0^1|\log(1-y)|\,dy=1/2$.
Expanding the two errors in each product shows that either finite sum
involving $q$ changes by at most $6\delta+8\cdot10^{-42}<10^{-10}$.
For the first sum the logarithm error is at most
$2\cdot10^{-42}\sum_{n=1}^{20}n(n+1)<10^{-10}$.
The script reserves $10^{-10}$ for each of the three comparisons.

\paragraph{Substitution.}
The projection formula simplifies to
\[
 \kappa_0=R+\frac{a^2G-2aD-D^2}{1+G}.
\]
We have $G>0.08023$, $0\le D<0.05115$, $R>0.10830$ and
$a>1.0456$. In this range $aG>D$, so the expression is increasing
in $a,G,R$ and decreasing in $D$. Substitution of the four rational
endpoints yields
\[
 \kappa_0>\frac{118901886941}{1350287500000}>0.0880567>0.088 .
\]

\clearpage
\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on fractional-part approximation in the series Complex Geometry of Integers. He selected the comparison at two and three scales for the opening example and requested the accompanying calculations and logs.

OpenAI's ChatGPT and Codex assisted with the mathematical development, proofs, literature review, verification programs and preparation of the English manuscript. AI tools generated most of the text. The programs check the opening example, the rational bounds in the appendix and the finite frequency comparisons in Section 7.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}